\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage[margin=1.2in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Powerfree sums of proper divisors: the squarefree and cubefree cases},pdfauthor={Joaquin Paz Marchese}}

\newcommand{\authorname}{Joaqu\'in Paz Marchese}
\newcommand{\authorshort}{J. Paz Marchese}
\newcommand{\authoraddress}{Uruguay}
\newcommand{\authoremail}{joaquin.pazmarchese@gmail.com}
\newcommand{\proofmodel}{OpenAI's GPT-6.3 Astra, used through ChatGPT at its two highest
reasoning levels (labelled Pro and Ultra)}
\newcommand{\secondreader}{Gemini~4~Neon (Google)}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{conjecture}{Conjecture (Pollack and Singha Roy)}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\PP}{\mathcal{P}}
\newcommand{\NN}{\mathcal{N}}
\newcommand{\lean}[1]{\texttt{#1}}

\title[Powerfree sums of proper divisors]{Powerfree sums of proper divisors:\\ the squarefree and cubefree cases}
\author[\authorshort]{\authorname}
\address{\authoraddress}
\email{\authoremail}
\date{December 16, 2026}

\begin{document}

\begin{abstract}
Let $s(n)=\sigma(n)-n$ denote the sum of the proper divisors of $n$. Pollack and Singha Roy
conjectured that, for each fixed $k\ge 2$, the equivalence ``$n$ is $k$-free if and only if $s(n)$
is $k$-free'' holds on a set of integers of asymptotic density $1$, and they proved this for
$k\ge 4$. We prove it for every $k\ge 2$, in the stronger form that the powerful parts of $n$ and
of $s(n)$ coincide for almost all $n$. The new ingredient is a count of lattice points by area.
Writing $n=AB$ with $A$ a product of large primes, the points $(A,s(A))$ that belong to a fixed
cofactor $B$ and a fixed prime $r$ with $r^2\mid s(n)$ have pairwise determinants that are nonzero
multiples of $r^2$, and $A$ can be chosen so that they lie in a very thin rectangle. The proof
was found by an AI system, working within the author's research on aliquot sequences; see the
statement of AI usage at the end of the paper. The proof has been formalized in Lean~4 relative to two classical results, the Brun--Titchmarsh inequality and
Dirichlet's theorem on primes in arithmetic progressions, which enter as explicit hypotheses.
\end{abstract}

\maketitle

\section{Introduction}

For a positive integer $n$ let $\sigma(n)$ be the sum of the divisors of $n$ and let
$s(n)=\sigma(n)-n$ be the sum of its proper divisors. Fix an integer $k\ge 2$. An integer is called
\emph{$k$-free} if it is not divisible by the $k$th power of a prime. By a classical theorem of
Gegenbauer the $k$-free integers have asymptotic density $1/\zeta(k)$. Pollack and Singha
Roy~\cite{PSR22} studied how often $s(n)$ is $k$-free and proposed the following.

\begin{conjecture}
Fix $k\ge 2$. On a set of integers $n$ of asymptotic density $1$,
\[
  n \text{ is $k$-free} \iff s(n) \text{ is $k$-free}.
\]
\end{conjecture}

This is Conjecture~1.1 of~\cite{PSR22}. The main theorem of~\cite{PSR22} establishes it for every
$k\ge 4$. The cases $k=2$ and $k=3$ were left open, and they are still described as conjectural
in~\cite{BCDDT24}; we are not aware of any later work settling them. As observed in~\cite{PSR22}, the conjecture would follow for all $k\ge 2$ from a
general conjecture of Erd\H{o}s, Granville, Pomerance and Spiro~\cite{EGPS90}, according to which the
preimage under $s$ of a set of density zero has density zero; very little is known in that direction
\cite{PPT18}. It is also noted in~\cite{PSR22} that the arguments of Luca and
Pomerance~\cite{LP15} show that $s(n)$ is squarefree on a set of positive lower density.

In this paper we prove the conjecture for all $k\ge 2$. For a positive integer $m$ write
$v_p(m)$ for the exponent of the prime $p$ in $m$, and let
\[
  \PP(m)=\prod_{p\,:\,v_p(m)\ge 2}p^{v_p(m)}
\]
be the \emph{powerful part} of $m$. Thus $m$ is $k$-free exactly when all the exponents in $\PP(m)$
are smaller than $k$.

\begin{theorem}\label{thm:main}
As $X\to\infty$, the number of integers $2\le n\le X$ with $\PP(s(n))\ne\PP(n)$ is $o(X)$.
\end{theorem}

\begin{corollary}\label{cor:psr}
For every fixed $k\ge 2$, the set of integers $n$ for which
``$n$ is $k$-free $\iff$ $s(n)$ is $k$-free'' has asymptotic density $1$. In particular the
set of $n$ for which $s(n)$ is $k$-free has asymptotic density $1/\zeta(k)$.
\end{corollary}

It is known since Alaoglu and Erd\H{o}s~\cite{AE44} that $\sigma(n)$ is divisible by every fixed
integer for almost all $n$, so that $n$ and $s(n)$ are divisible by the same small prime powers for
almost all $n$. The content of Theorem~\ref{thm:main} is therefore the following statement about
large primes.

\begin{theorem}\label{thm:tail}
There is an absolute constant $C$ such that, for every integer $K\ge 2$,
\[
  \limsup_{X\to\infty}\ \frac1X\,\#\bigl\{\,2\le n\le X:\ r^2\mid s(n)\ \text{for some prime } r>K\,\bigr\}
  \ \le\ \frac{C}{K^{1/3}}.
\]
One can take $C=168$.
\end{theorem}

\subsection*{The method}
The argument of~\cite{PSR22} for large moduli runs as follows. Write $n=AB$ with $\gcd(A,B)=1$ and
$A$ squarefree. If $d\mid s(n)$ and $\gcd(A\sigma(B),d)=1$, then $\sigma(A)/A\equiv B/\sigma(B)
\pmod d$, so that any two admissible values $A_1,A_2$ belonging to the same $B$ satisfy
$\sigma(A_1)A_2\equiv A_1\sigma(A_2)\pmod d$. In~\cite{PSR22} the divisor $A$ is chosen with
$\sigma(A)<d^{1/2}$; then the difference $\sigma(A_1)A_2-A_1\sigma(A_2)$ is smaller than $d$ in
absolute value, hence it vanishes, and a theorem of Wirsing~\cite{Wir59} bounds the number of $A$
with a prescribed value of $\sigma(A)/A$. The saving obtained in this way is a factor $d^{1/4}$,
which, summed over $d=p^k$, is sufficient only when $k\ge 4$. (A similar vanishing device is used in
recent work on amicable numbers~\cite{Pol26}.)

We keep the congruence but we do not ask the determinant to vanish. For a fixed prime $r$ and a
fixed cofactor $B$ with $r\nmid\sigma(B)$, the points $(A,s(A))\in\mathbb{Z}^2$ coming from integers
$n=AB$ with $r^2\mid s(n)$ have pairwise determinants divisible by $r^2$. If $A$ is odd and
squarefree these determinants are never zero, because $A\mapsto\sigma(A)/A$ is injective on odd
squarefree integers (Lemma~\ref{lem:slopes}). The triangles spanned by the origin and two
points of neighbouring slopes therefore have area at least $r^2/2$ and disjoint interiors, so
that a rectangle $[0,U]\times[0,V]$ contains at most $1+2UV/r^2$ such points
(Lemma~\ref{lem:area}). This is useful only if the rectangle is thin. We arrange this by taking for
$A$ a product of large prime factors of $n$ with
\[
  A> r(\log X)^{8}\qquad\text{and}\qquad s(A)\le r(\log X)^{-6},
\]
which is possible for all $n$ outside a set of small density by a two-step choice of $A$
(Proposition~\ref{prop:choice}). The saving is then a power of $\log X$ for each prime
$r>(\log X)^{10}$, which is enough; no restriction of the form $k\ge 4$ arises. Primes
$r\le(\log X)^{10}$ are handled by fixing $m=n/P^+(n)$, as in~\cite[Section~3]{PSR22}, and
applying the Brun--Titchmarsh inequality to the largest prime factor $P^+(n)$.

Neither Wirsing's theorem nor the results of~\cite{Pol14} are used. Apart from Dirichlet's theorem
on primes in arithmetic progressions (in Lemma~\ref{lem:small}), the only analytic inputs are
Mertens' estimates and the Brun--Titchmarsh inequality.

\subsection*{About this paper}
The proof presented here was found by an AI system, working from the author's questions and
intuitions about aliquot sequences; the statement of AI usage at the end of the paper says who did
what. Because the argument comes from an AI system, we have written every estimate with explicit
constants, and we have formalized the proof in Lean~4. The formalization derives Theorem~\ref{thm:main} from two
classical results that are taken as explicit hypotheses and are not proved in it: the
Brun--Titchmarsh inequality (Lemma~\ref{lem:BT}) and the form of Dirichlet's theorem used in
Lemma~\ref{lem:small}(ii). Every other step is machine-checked: the area argument of
Section~\ref{sec:area}, the choice of $A$ of Section~\ref{sec:choice}, the count of the
exceptional set, the treatment of the three ranges of primes, and the passages to the limit. The
formal proof has the structure of the proof printed here, but it is written with integers and
rational numbers only, and it replaces Mertens' estimates by more elementary arguments.
Section~\ref{sec:lean} describes the differences and says precisely what has been machine-checked
and what has not.

\subsection*{Notation}
The letters $p,q,r,\ell,P$ denote primes. We write $\omega(m)$ for the number of distinct prime
factors of $m$ and $P^+(m)$ for the largest prime factor of $m>1$. We write $p\parallel m$ when
$p\mid m$ and $p^2\nmid m$. The logarithm is the natural one. ``Almost all $n$'' means all $n$
outside a set of asymptotic density zero. All constants are absolute unless a dependence is
indicated, and $\pi(y;k,a)$ is the number of primes $p\le y$ with $p\equiv a\pmod k$.

\section{Preliminaries}\label{sec:prelim}

\begin{lemma}\label{lem:trivial}
For every integer $n\ge 1$ we have $\sigma(n)\le n(1+\log n)$, hence $s(n)\le n\log n$. Moreover
$s(n)\ge 1$ for $n\ge 2$, and $s(p)=1$ for every prime $p$.
\end{lemma}

\begin{proof}
$\sigma(n)/n=\sum_{d\mid n}1/d\le\sum_{d\le n}1/d\le 1+\log n$. The rest is clear.
\end{proof}

\begin{lemma}[Mertens]\label{lem:mertens}
There is an absolute constant $c_0\ge 1$ such that for all real numbers $2\le y\le z$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item $\displaystyle\sum_{y\le p\le z}\frac1p\ \le\ \log\frac{\log z}{\log y}+\frac{c_0}{\log y}$;
\item $\displaystyle\sum_{p\le z}\frac{\log p}{p}\ \le\ \log z+c_0$;
\item $\displaystyle\prod_{y\le p\le z}\Bigl(1+\frac1p\Bigr)\ \le\ \prod_{y\le p\le z}\Bigl(1-\frac1p\Bigr)^{-1}\ \le\ c_0\,\frac{\log z}{\log y}$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Mertens' theorems \cite[Theorem~2.7]{MV07}, $\sum_{p\le x}(\log p)/p=\log x+O(1)$ and
$\sum_{p\le x}1/p=\log\log x+b+O(1/\log x)$ for $x\ge 2$, with an absolute constant $b$. The first
estimate gives (b). Subtracting the second estimate at $x=y$ from the same estimate at $x=z$ bounds
the sum over $y<p\le z$; the term $p=y$, which is present when $y$ is prime, adds at most
$1/y\le 1/\log y$. This gives (a), with some absolute constant $c>0$ in place of $c_0$. Using
$-\log(1-t)\le t+t^2$ for $0\le t\le\frac12$, the bound (a), and $\sum_p p^{-2}<1$, we get (c)
with the constant $\exp(1+c/\log 2)$. We let $c_0$ be the larger of the two constants.
\end{proof}

\begin{lemma}[Brun--Titchmarsh]\label{lem:BT}
Let $k\ge 1$ and $a$ be coprime integers and let $y>k$ be real. Then
\[
  \pi(y;k,a)\ \le\ \frac{2y}{\varphi(k)\log(y/k)}.
\]
\end{lemma}

\begin{proof}
By \cite[Theorem~2]{MV73}, for all real $x>0$ and $y>k$,
\[
  \pi(x+y;k,a)-\pi(x;k,a)<\frac{2y}{\varphi(k)\log(y/k)} .
\]
Apply this with $0<x<2$. (See also \cite[Theorem~3.9]{MV07}.)
\end{proof}

\begin{lemma}[Small primes]\label{lem:small}
Let $p$ be a prime and $t\ge 1$ an integer.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item Let $n\ge 2$. If some prime $\ell\equiv -1\pmod{p^t}$ satisfies $\ell\parallel n$, then
$p^t\mid\sigma(n)$, and for every $0\le j\le t$ we have $p^j\mid s(n)\iff p^j\mid n$. In particular
$v_p(s(n))=v_p(n)$ whenever $v_p(n)<t$.
\item The set of integers $n$ for which no prime $\ell\equiv -1\pmod{p^t}$ satisfies
$\ell\parallel n$ has asymptotic density zero.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Since $\ell\parallel n$ we have $\sigma(n)=(\ell+1)\sigma(n/\ell)$, which is divisible by $p^t$.
If $j\le t$ then $p^j\mid\sigma(n)=s(n)+n$, so $p^j$ divides $s(n)$ if and only if it divides $n$.
If $e=v_p(n)<t$, taking $j=e$ and $j=e+1$ gives $v_p(s(n))=e$ (recall $s(n)\ge 1$).

(ii) Let $\ell_1<\dots<\ell_J$ be primes congruent to $-1$ modulo $p^t$. Whether $\ell_i\parallel n$
depends only on $n$ modulo $\ell_i^2$, and exactly $\ell_i-1$ residue classes modulo $\ell_i^2$ have
this property. By the Chinese remainder theorem, the number of $n\le x$ such that $\ell_i\parallel n$
for no $i\le J$ is at most
\[
  x\prod_{i\le J}\Bigl(1-\frac{\ell_i-1}{\ell_i^2}\Bigr)+\prod_{i\le J}\ell_i^2
  \ \le\ x\exp\Bigl(-\frac12\sum_{i\le J}\frac1{\ell_i}\Bigr)+\prod_{i\le J}\ell_i^2 .
\]
By Dirichlet's theorem the series $\sum 1/\ell$ over the primes $\ell\equiv-1\pmod{p^t}$ diverges
\cite[Chapter~4]{MV07}. Hence the upper density of the set in (ii) is at most
$\exp(-\frac12\sum_{i\le J}1/\ell_i)$ for every $J$, that is, it is zero.
\end{proof}

\section{The area argument}\label{sec:area}

\subsection{The splitting identity and the determinant}

\begin{lemma}\label{lem:split}
If $\gcd(A,B)=1$ then $s(AB)=A\,s(B)+s(A)\,\sigma(B)$.
\end{lemma}

\begin{proof}
$s(AB)=\sigma(A)\sigma(B)-AB=(s(A)+A)\sigma(B)-AB=s(A)\sigma(B)+A(\sigma(B)-B)$.
\end{proof}

Let $D\ge 1$ and suppose that $A_1,A_2$ are both coprime to $B$ and that $D$ divides both $s(A_1B)$
and $s(A_2B)$. By Lemma~\ref{lem:split},
\begin{equation}\label{eq:det}
  \sigma(B)\bigl(A_1s(A_2)-A_2s(A_1)\bigr)=A_1\,s(A_2B)-A_2\,s(A_1B)\equiv 0\pmod D .
\end{equation}
Consequently, if $\gcd(\sigma(B),D)=1$, then $D$ divides the determinant $A_1s(A_2)-A_2s(A_1)$ of the
two points $(A_1,s(A_1))$ and $(A_2,s(A_2))$.

\subsection{Distinct slopes}

\begin{lemma}\label{lem:slopes}
Let $A_1\ne A_2$ be odd squarefree positive integers. Then $A_1\sigma(A_2)\ne A_2\sigma(A_1)$;
equivalently, $A_1s(A_2)-A_2s(A_1)\ne 0$.
\end{lemma}

\begin{proof}
The two statements are equivalent because $A_1\sigma(A_2)-A_2\sigma(A_1)=A_1s(A_2)-A_2s(A_1)$.
Suppose that $A_1\sigma(A_2)=A_2\sigma(A_1)$. Let $g=\gcd(A_1,A_2)$ and $A_i=ga_i$. Since the $A_i$
are squarefree, $\gcd(g,a_i)=1$ and $\sigma(A_i)=\sigma(g)\sigma(a_i)$, so
$a_1\sigma(a_2)=a_2\sigma(a_1)$ with $\gcd(a_1,a_2)=1$ and $a_1\ne a_2$. Let $p$ be the largest prime
dividing $a_1a_2$; by symmetry we may assume $p\mid a_1$. Then $p\nmid a_2$, so $p$ divides
$\sigma(a_1)=\prod_{q\mid a_1}(q+1)$, and thus $p\mid q+1$ for some prime $q\mid a_1$. Here $q\le p$,
and $q\ne p$ because $p\nmid p+1$. Hence $q+1\le p$, which forces $q+1=p$. This is impossible:
$q+1$ is even and $p$ is odd.
\end{proof}

\subsection{The area lemma}
For two points $z=(a,b)$ and $z'=(a',b')$ of the plane we write $\det(z,z')=ab'-a'b$.

\begin{lemma}[Area lemma]\label{lem:area}
Let $U,V>0$ be real numbers and $D\ge 1$ an integer. Let $S$ be a finite set of points
$(a,b)\in\mathbb{Z}^2$ with $0<a\le U$ and $0<b\le V$, such that for any two distinct points
$z,z'\in S$ the determinant $\det(z,z')$ is a nonzero multiple of $D$. Then
\[
  \#S\ \le\ 1+\frac{2UV}{D}.
\]
\end{lemma}

The geometric reason is this. Order the points by slope. The triangles spanned by the origin and
two consecutive points have disjoint interiors, each has area $\frac12|\det|\ge D/2$, and all of them
lie in the rectangle $[0,U]\times[0,V]$, which has area $UV$. The proof below turns this picture
into algebra, in the form that was formalized.

\begin{proof}
For a point $z=(a,b)$ with $0<a\le U$ and $0<b\le V$ put
\[
  G(z)=\begin{cases} U^2b/a & \text{if } bU\le Va,\\[2pt] 2UV-V^2a/b & \text{if } bU> Va.\end{cases}
\]
(This is twice the area of the part of the rectangle that lies below the ray from the origin through
$z$.) We claim:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item $0\le G(z)\le 2UV$;
\item if $z=(a,b)$ and $z'=(a',b')$ are two such points and $\Delta:=\det(z,z')>0$, then
$\Delta\le G(z')-G(z)$.
\end{enumerate}
For (i): if $bU\le Va$ then $0<G(z)=U\cdot(Ub/a)\le UV$; if $bU>Va$ then $0<V^2a/b=V\cdot(Va/b)<UV$,
so $UV<G(z)<2UV$.

For (ii) there are four cases.
If $bU\le Va$ and $b'U\le Va'$, then $G(z')-G(z)=U^2\Delta/(aa')\ge\Delta$ because $aa'\le U^2$.
If $bU>Va$ and $b'U>Va'$, then $G(z')-G(z)=V^2\Delta/(bb')\ge\Delta$ because $bb'\le V^2$.
If $bU\le Va$ and $b'U>Va'$, then a direct expansion gives
\[
  ab'\bigl(G(z')-G(z)-\Delta\bigr)=\Delta\,(UV-ab')+(Ub'-Va')(Va-Ub)\ \ge\ 0,
\]
since $ab'\le UV$, $Ub'>Va'$ and $Va\ge Ub$. Finally the case $bU>Va$, $b'U\le Va'$ cannot occur,
since it gives
$b/a>V/U\ge b'/a'$, contradicting $\Delta>0$.

Now let $N=\#S$. If $N\le 1$ there is nothing to prove, so let $N\ge 2$. No two points of $S$ have
the same slope $b/a$, since their determinant is not zero. Let $z_1,\dots,z_N$ be the points of $S$ in order of increasing slope. For $1\le i<N$ the
determinant $\det(z_i,z_{i+1})$ is positive and divisible by $D$, hence at least $D$. By (ii) and
(i),
\[
  (N-1)D\ \le\ \sum_{i=1}^{N-1}\det(z_i,z_{i+1})\ \le\ \sum_{i=1}^{N-1}\bigl(G(z_{i+1})-G(z_i)\bigr)
  =G(z_N)-G(z_1)\ \le\ 2UV. \qedhere
\]
\end{proof}

\subsection{The counting proposition}

\begin{proposition}\label{prop:count}
Let $r$ be a prime, let $B\ge 1$ be an integer with $r\nmid\sigma(B)$, and let $U,V>0$ be real. The
number of integers $A$ such that
\[
  A>1,\quad A \text{ odd and squarefree},\quad \gcd(A,B)=1,\quad A\le U,\quad s(A)\le V,\quad
  r^2\mid s(AB)
\]
is at most $1+2UV/r^2$.
\end{proposition}

\begin{proof}
Let $S$ be the set of points $(A,s(A))$ for the integers $A$ in question; $A\mapsto(A,s(A))$ is
injective, and $0<A\le U$, $0<s(A)\le V$. For two distinct such integers $A_1,A_2$, the determinant
$A_1s(A_2)-A_2s(A_1)$ is divisible by $r^2$ by~\eqref{eq:det} with $D=r^2$, and it is not zero by
Lemma~\ref{lem:slopes}. Apply Lemma~\ref{lem:area} with $D=r^2$.
\end{proof}

\begin{remark}
With $U$ and $V$ of the same order of magnitude, Proposition~\ref{prop:count} is useless for our
purpose. Its strength comes from the fact that $s(A)/A$ is very small when $A$ is a product of a
bounded number of large primes, so that one may take $V$ much smaller than $U$.
\end{remark}

\section{The exceptional set}\label{sec:exc}

Throughout Sections~\ref{sec:exc}--\ref{sec:tail} we fix a real number $\eta$ with
$0<\eta\le\frac1{20}$, we let $X\ge 3$ be a real number, and we put
\[
  L=\log X,\qquad Z=X^{\eta^2}.
\]
We assume that $X$ is so large, in terms of $\eta$, that
\begin{equation}\label{eq:large}
  L\ \ge\ \max\Bigl\{3,\frac2\eta\Bigr\},\qquad Z\ \ge\ \max\Bigl\{L^{40},\frac4{\eta^2}\Bigr\},
  \qquad X^{\eta}\ \ge\ 2L^{9}.
\end{equation}
In particular $Z>2$, $\log(2X)\le 2L$ and $1+\log(2X)\le 3L$.

For an integer $n$ let $u(n)=\prod_{p<Z}p^{v_p(n)}$ be its $Z$-smooth part and let
$T(n)=\prod_{p\ge Z,\ p\mid n}p$. Consider the following conditions on an integer $n\in(X,2X]$.
\begin{enumerate}[label=\textup{(G\arabic*)},leftmargin=3.2em]
\item Every prime $p\ge Z$ dividing $n$ divides it exactly once. \label{G1}
\item $T(n)\ge X^{1-\eta}$. \label{G2}
\item $n$ has no prime factor in the interval $[X^{1/2-2\eta},X^{1/2+2\eta}]$. \label{G3}
\item There do not exist a prime $q\ge Z$ dividing $n$ and a divisor $R$ of $n/q$, all of whose
prime factors are $\ge Z$, such that $L^{-16}\le R/q\le L^{16}$. \label{G4}
\end{enumerate}
Under \ref{G1} we have $n=u(n)T(n)$, and $T(n)$ is an odd squarefree divisor of $n$ coprime to
$n/T(n)$. We write $\NN=\NN_\eta(X)$ for the set of $n\in(X,2X]$ satisfying \ref{G1}--\ref{G4}.

\begin{lemma}\label{lem:exc}
Assume~\eqref{eq:large}. The number of $n\in(X,2X]$ not in $\NN$ is at most
\[
  22\,\eta X+E_\eta(X)\,X,\qquad
  E_\eta(X)=\frac4Z+\frac{2(c_0+c_1)}{\eta L}+\frac{5c_0}{L}+\frac{4c_0(32\log L+c_0)}{\eta^4L},
\]
where $c_0$ is the constant of Lemma~\ref{lem:mertens} and $c_1=\sum_p\frac{\log p}{p(p-1)}$. In
particular, for fixed $\eta$ we have $E_\eta(X)\to 0$ as $X\to\infty$.
\end{lemma}

\begin{proof}
\emph{Failure of \ref{G1}.} The number of $n\le 2X$ divisible by $p^2$ for some $p\ge Z$ is at most
$\sum_{m\ge Z}2X/m^2\le 4X/Z$.

\emph{\ref{G1} holds and \ref{G2} fails.} We have
\[
  \sum_{n\le 2X}\log u(n)=\sum_{p<Z}\log p\sum_{j\ge 1}\Bigl\lfloor\frac{2X}{p^j}\Bigr\rfloor
  \le 2X\sum_{p<Z}\frac{\log p}{p-1}\le 2X\,(\log Z+c_0+c_1)
\]
by Lemma~\ref{lem:mertens}(b). Hence the number of $n\le 2X$ with $u(n)>X^{\eta}$, that is, with
$\log u(n)>\eta L$, is at most
\[
  \frac{2X(\eta^2L+c_0+c_1)}{\eta L}=2\eta X+\frac{2(c_0+c_1)X}{\eta L}.
\]
If $n\in(X,2X]$ satisfies \ref{G1} and $u(n)\le X^\eta$, then $T(n)=n/u(n)>X^{1-\eta}$.

\emph{Failure of \ref{G3}.} The number of $n\le 2X$ with a prime factor in
$[X^{1/2-2\eta},X^{1/2+2\eta}]$ is at most $2X$ times the sum of $1/p$ over these primes. By
Lemma~\ref{lem:mertens}(a) this sum is at most
\[
  \log\frac{1+4\eta}{1-4\eta}+\frac{c_0}{(\frac12-2\eta)L}\ \le\ 10\,\eta+\frac{5c_0}{2L},
\]
where we used $\log\frac{1+t}{1-t}\le\frac{2t}{1-t^2}\le\frac{25}{12}\,t$ for $0\le t\le\frac15$ and
$\frac12-2\eta\ge\frac25$.

\emph{\ref{G1} holds and \ref{G4} fails.} Let $(q,R)$ be as in \ref{G4}. By \ref{G1}, $R$ is
squarefree and coprime to $q$, so $qR\mid n$ and $R\le 2X$. Hence the number of such $n$ is at most
\[
  \sum_{R}\ \sum_{q}\ \frac{2X}{qR},
\]
where $R$ runs over the squarefree integers $R\le 2X$ all of whose prime factors are $\ge Z$, and
$q$ runs over the primes with $q\ge Z$ and $RL^{-16}\le q\le RL^{16}$. Fix $R$ and put
$y=\max\{Z,RL^{-16}\}$, $z=RL^{16}$. If $y\le z$, then $\log z-\log y\le 32\log L$ and
$\log y\ge\log Z=\eta^2L$, so by Lemma~\ref{lem:mertens}(a)
\[
  \sum_q\frac1q\ \le\ \log\Bigl(1+\frac{\log z-\log y}{\log y}\Bigr)+\frac{c_0}{\log y}
  \ \le\ \frac{32\log L+c_0}{\eta^2L}.
\]
By Lemma~\ref{lem:mertens}(c),
$\sum_R 1/R\le\prod_{Z\le p\le 2X}(1+1/p)\le c_0\log(2X)/\log Z\le 2c_0/\eta^2$. The number of $n$
in this case is therefore at most $4c_0(32\log L+c_0)X/(\eta^4L)$.

Adding the four bounds proves the lemma.
\end{proof}

\section{The choice of \texorpdfstring{$A$}{A}}\label{sec:choice}

\begin{lemma}[Two-step selection]\label{lem:select}
Let $m\ge 1$, let $q_1,\dots,q_m$ be real numbers greater than $1$, and let $1\le a\le b$ be real
numbers. Assume that
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item $\prod_{i\ne j}q_i>a$ for every $1\le j\le m$;
\item for all $1\le j<t\le m$, the number $\rho=q_{j+1}q_{j+2}\cdots q_t/q_j$ does not satisfy
$a/b<\rho<b/a$.
\end{enumerate}
Then there are a set $I\subseteq\{1,\dots,m\}$ and an element $l\in I$ with $i\le l$ for all
$i\in I$, such that
\[
  \prod_{i\in I}q_i>b\qquad\text{and}\qquad\prod_{i\in I\setminus\{l\}}q_i\le a .
\]
\end{lemma}

\begin{proof}
By (a) the product of all the $q_i$ exceeds $a$. Let $j\ge 1$ be least such that
$A_0:=q_1\cdots q_j>a$. Then $A_0/q_j=q_1\cdots q_{j-1}\le a$; for $j=1$ this is the empty product
$1\le a$. If $A_0>b$ we take $I=\{1,\dots,j\}$ and $l=j$.

Suppose that $a<A_0\le b$. By (a), $q_1\cdots q_{j-1}\cdot q_{j+1}\cdots q_m>a$, while
$q_1\cdots q_{j-1}\le a$. Let $t>j$ be least such that
$A_1:=q_1\cdots q_{j-1}\cdot q_{j+1}\cdots q_t>a$. Then $A_1/q_t\le a$. If we had $A_1\le b$, then
both $A_0$ and $A_1$ would lie in $(a,b]$, and $\rho=A_1/A_0=q_{j+1}\cdots q_t/q_j$ would satisfy
$a/b<\rho<b/a$, contrary to (b). Hence $A_1>b$, and we take
$I=\{1,\dots,j-1\}\cup\{j+1,\dots,t\}$ and $l=t$.
\end{proof}

\begin{lemma}[Thinness]\label{lem:thin}
Let $Q\ge 1$ and let $A$ be a squarefree positive integer all of whose prime factors are $\ge Q$.
Then
\[
  (Q+1)\,s(A)\ \le\ \omega(A)\,\sigma(A).
\]
If moreover $2\omega(A)\le Q$, then $s(A)\le 2\omega(A)A/Q$.
\end{lemma}

\begin{proof}
Every proper divisor of $A$ divides $A/p$ for some prime $p\mid A$, and $\sigma(A/p)=\sigma(A)/(p+1)$
since $A$ is squarefree. Hence
$s(A)\le\sum_{p\mid A}\sigma(A/p)\le\omega(A)\sigma(A)/(Q+1)$. For the second statement write
$k=\omega(A)$ and $\sigma(A)=A+s(A)$: we get $(Q+1-k)s(A)\le kA$, and $Q+1-k\ge Q/2$.
\end{proof}

\begin{proposition}\label{prop:choice}
Assume~\eqref{eq:large}. Let $n\in\NN$ and let $r$ be a prime with
\[
  L^{10}<r\le(2X\log 2X)^{1/2}.
\]
Then there is a factorization $n=AB$ such that
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item $A>1$ is odd and squarefree, and $\gcd(A,B)=1$;
\item $A>rL^{8}$;
\item $s(A)\le r/L^{6}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $q_1>q_2>\dots>q_m$ be the primes $\ge Z$ dividing $n$. By \ref{G1} each divides $n$ exactly
once, and $q_1\cdots q_m=T(n)\ge X^{1-\eta}$ by \ref{G2}; in particular $m\ge 1$. Since
$Z^m\le n\le 2X$ we have $m\le\log(2X)/\log Z\le 2/\eta^2$. Any product $A$ of some of the $q_i$ is
odd (because $Z>2$), squarefree, and coprime to $n/A$. Note also that, by~\eqref{eq:large},
\begin{equation}\label{eq:rsize}
  rL^{8}\ \le\ (4XL)^{1/2}L^{8}\ \le\ X^{1/2}\cdot 2L^{9}\ \le\ X^{1/2+\eta}
  \qquad\text{and}\qquad \frac r{L^8}<X^{1/2}.
\end{equation}

\emph{Case 1: $q_1>X^{1/2+2\eta}$.} Take $A=q_1$. Then $A>X^{1/2+2\eta}>rL^8$ by~\eqref{eq:rsize}, and
$s(A)=1\le r/L^6$ because $r>L^{10}$.

\emph{Case 2: $q_1\le X^{1/2+2\eta}$.} By \ref{G3} we then have $q_i<X^{1/2-2\eta}$ for all $i$. We
apply Lemma~\ref{lem:select} with $a=r/L^{8}$ and $b=rL^{8}$. Here $a\ge 1$ because $r>L^{10}$.
Hypothesis (a) holds because, for every $j$,
\[
  \prod_{i\ne j}q_i=\frac{T(n)}{q_j}>\frac{X^{1-\eta}}{X^{1/2-2\eta}}=X^{1/2+\eta}>a
\]
by~\eqref{eq:rsize}. For hypothesis (b), let $j<t$ and put $q=q_j$ and $R=q_{j+1}\cdots q_t$. Then
$q\ge Z$ is a prime dividing $n$, and $R$ is a divisor of $n/q$ all of whose prime factors are
$\ge Z$. By \ref{G4}, $R/q$ does not lie in $[L^{-16},L^{16}]=[a/b,b/a]$. Lemma~\ref{lem:select}
gives a set $I$ with largest element $l$; let $A=\prod_{i\in I}q_i$. Then $A>b=rL^{8}$, the least
prime factor of $A$ is $q_l$, and $A/q_l\le a=r/L^{8}$. Let $k=\omega(A)\le m\le 2/\eta^2$.
By~\eqref{eq:large}, $2k\le 4/\eta^2\le Z\le q_l$, so Lemma~\ref{lem:thin} with $Q=q_l$ gives
\[
  s(A)\ \le\ \frac{2kA}{q_l}\ \le\ \frac{4}{\eta^2}\cdot\frac{r}{L^{8}}\ \le\ \frac{r}{L^{6}},
\]
because $L\ge 2/\eta$.
\end{proof}

\section{Large square divisors of \texorpdfstring{$s(n)$}{s(n)}}\label{sec:tail}

We keep the notation and the assumption~\eqref{eq:large} of Section~\ref{sec:exc}. If $n\in(X,2X]$
and $r$ is a prime with $r^2\mid s(n)$, then $r^2\le s(n)\le n\log n$ by Lemma~\ref{lem:trivial}, so
\begin{equation}\label{eq:rmax}
  r\ \le\ (2X\log 2X)^{1/2}.
\end{equation}

\subsection{Primes \texorpdfstring{$r>L^{10}$}{r > L\textasciicircum 10}}

\begin{proposition}\label{prop:large}
Assume~\eqref{eq:large}. The number of $n\in\NN$ such that $r^2\mid s(n)$ for some prime
$r>L^{10}$ is at most $34X/L^{4}$.
\end{proposition}

\begin{proof}
Let $n\in\NN$ and let $r>L^{10}$ be a prime with $r^2\mid s(n)$. We distinguish three cases.

\emph{(i) $r^2\mid n$.} The number of $n\le 2X$ divisible by the square of a prime $r>L^{10}$ is at
most $\sum_{m>L^{10}}2X/m^2\le 4X/L^{10}$.

\emph{(ii) $r\parallel n$.} Write $n=rm$ with $r\nmid m$; then $m<2X/L^{10}$. Since
$\sigma(n)=(r+1)\sigma(m)$ and $r\mid s(n)=\sigma(n)-n$, we get $r\mid\sigma(m)$. For a given $m$,
the number of primes $r>L^{10}$ dividing $\sigma(m)$ is at most
$2\log(2X)/(10\log L)\le L$, because $\sigma(m)\le 2X(1+\log 2X)\le(2X)^2$ by
Lemma~\ref{lem:trivial}. Hence the number of pairs $(m,r)$, and therefore the number of $n$, is
at most $2X/L^{9}$.

\emph{(iii) $r\nmid n$.} By~\eqref{eq:rmax} and Proposition~\ref{prop:choice} we can write $n=AB$ with
$A>1$ odd and squarefree, $\gcd(A,B)=1$, $A>rL^{8}$ and $s(A)\le r/L^{6}$. Then
\[
  B=\frac nA<\frac{2X}{rL^{8}}\qquad\text{and}\qquad A\le\frac{2X}{B}.
\]
Since $r\mid s(n)$ and $r\nmid n$, we have $r\nmid\sigma(n)=\sigma(A)\sigma(B)$, so $r\nmid\sigma(B)$.
For fixed $r$ and $B$, the integer $n$ is determined by $A$, and Proposition~\ref{prop:count} with
$U=2X/B$ and $V=r/L^{6}$ shows that the number of possible $A$ is at most
\[
  1+\frac{2UV}{r^2}=1+\frac{4X}{BrL^{6}}.
\]
Summing over the integers $B<2X/(rL^{8})$ we find that, for a fixed prime $r$, the number of
$n\in\NN$ in case~(iii) is at most
\[
  \frac{2X}{rL^{8}}+\frac{4X}{rL^{6}}\sum_{B\le 2X}\frac1B
  \ \le\ \frac{2X}{rL^{8}}+\frac{4X\,(1+\log 2X)}{rL^{6}}\ \le\ \frac{14X}{rL^{5}} .
\]
Finally we sum over $r$. By~\eqref{eq:rmax} and~\eqref{eq:large},
$\sum_{r\le(2X\log 2X)^{1/2}}1/r\le 1+\frac12\log(2X\log 2X)\le 2L$, where the sum is extended to
all integers $r$. So case~(iii) contributes at most $28X/L^{4}$.

Altogether we obtain at most $4X/L^{10}+2X/L^{9}+28X/L^{4}\le 34X/L^{4}$ integers $n$.
\end{proof}

\subsection{Primes \texorpdfstring{$K<r\le L^{10}$}{K < r <= L\textasciicircum 10}}

\begin{proposition}\label{prop:medium}
Assume~\eqref{eq:large} and let $K\ge 2$ be an integer. The number of $n\in\NN$ such that
$r^2\mid s(n)$ for some prime $r$ with $K<r\le L^{10}$ is at most
\[
  \frac{144\,X}{\eta^2K}.
\]
\end{proposition}

\begin{proof}
Let $n\in\NN$ and let $r$ be a prime with $K<r\le L^{10}$ and $r^2\mid s(n)$. Let $P=P^+(n)$. By
\ref{G2} and \ref{G1} we have $P\ge Z$ and $P\parallel n$. Write $n=mP$, so that $P\nmid m$ and
$m\le 2X/Z$. Here $m\ge 2$, since $s(P)=1$. By Lemma~\ref{lem:split} (with $A=P$, $B=m$),
\begin{equation}\label{eq:mP}
  s(n)=s(m)\,P+\sigma(m).
\end{equation}
Let $g=\gcd(s(m),r^2)\in\{1,r,r^2\}$, and write $s(m)=gu$ and $r^2=gM$, so that $\gcd(u,M)=1$. Two
observations follow from $r^2\mid s(m)P+\sigma(m)$. First, $g\mid\sigma(m)$, hence
$g\mid\sigma(m)-s(m)=m$. Second, if $P'$ is another prime with $r^2\mid s(m)P'+\sigma(m)$, then
$gM\mid gu(P-P')$, so $M\mid P-P'$ because $\gcd(u,M)=1$. Thus, for given $r$ and $m$, all
admissible primes $P$ lie in a single residue class $a$ modulo $M$; and $\gcd(a,M)=1$, because
$P\ge Z>L^{10}\ge r$.

Since $n$ is determined by $m$ and $P$, and $P\le 2X/m$, the number of $n$ belonging to a given pair
$(r,m)$ is at most $\pi(y;M,a)$ with $y=2X/m$. Now $y\ge Z\ge L^{40}\ge M^2$
by~\eqref{eq:large}, so $\log(y/M)\ge\frac12\log y\ge\frac12\eta^2L$, and $\varphi(M)\ge M/2$.
Lemma~\ref{lem:BT} gives
\[
  \pi(y;M,a)\ \le\ \frac{2y}{\varphi(M)\log(y/M)}\ \le\ \frac{8y}{M\eta^2L}
  =\frac{16X}{\eta^2L}\cdot\frac{g}{m\,r^2}.
\]
(When $M=1$ this is the case $k=1$ of Lemma~\ref{lem:BT}.) We sum over $m$. Write
$g(m)=\gcd(s(m),r^2)$; we have seen that $g(m)\mid m$ for every $m$ that occurs. For each
$d\in\{1,r,r^2\}$, the integers $m\le 2X$ with $g(m)=d$ and $d\mid m$ are of the form $m=dm'$ with
$m'\le 2X/d$, and for them $g(m)/m=1/m'$. Hence
\[
  \sum_{\substack{m\le 2X\\ g(m)\mid m}}\frac{g(m)}{m}\ \le\ \sum_{d\in\{1,r,r^2\}}\ \sum_{m'\le 2X/d}\frac1{m'}
  \ \le\ 3\,(1+\log 2X)\ \le\ 9L .
\]
Hence, for a fixed prime $r$, the number of $n$ is at most $144X/(\eta^2r^2)$. Summing over $r>K$
and using $\sum_{r>K}r^{-2}\le 1/K$ gives the result.
\end{proof}

\subsection{Conclusion}

\begin{proposition}\label{prop:dyadic}
Let $0<\eta\le\frac1{20}$ and let $K\ge 2$ be an integer. There is $X_0=X_0(\eta)$ such that for
all $X\ge X_0$,
\[
  \#\bigl\{\,n\in(X,2X]:\ r^2\mid s(n)\ \text{for some prime } r>K\,\bigr\}
  \ \le\ \Bigl(24\,\eta+\frac{144}{\eta^2K}\Bigr)X .
\]
\end{proposition}

\begin{proof}
Choose $X_0$ so large that~\eqref{eq:large} holds for $X\ge X_0$ and, in the notation of
Lemma~\ref{lem:exc}, $E_\eta(X)+34/L^{4}\le 2\eta$. By Lemma~\ref{lem:exc} at most
$22\eta X+E_\eta(X)X$ integers $n\in(X,2X]$ lie outside $\NN$. For $n\in\NN$ and a prime $r>K$ with
$r^2\mid s(n)$, either $r>L^{10}$ or $K<r\le L^{10}$, and Propositions~\ref{prop:large}
and~\ref{prop:medium} bound the number of such $n$ by $34X/L^{4}+144X/(\eta^2K)$. (If $K\ge L^{10}$
the second case does not occur.)
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tail}]
Let $\beta=24\eta+144/(\eta^2K)$ and let $N(X)$ be the number of $2\le n\le X$ such that
$r^2\mid s(n)$ for some prime $r>K$. By Proposition~\ref{prop:dyadic}, $N(2Y)-N(Y)\le\beta Y$ for all $Y\ge X_0$. Given
$X\ge X_0$, let $j\ge 0$ be the largest integer with $X/2^j\ge X_0$. Then
\[
  N(X)=N\bigl(X/2^j\bigr)+\sum_{i=1}^{j}\Bigl(N\bigl(X/2^{i-1}\bigr)-N\bigl(X/2^{i}\bigr)\Bigr)
  \ \le\ 2X_0+\beta X\sum_{i\ge 1}2^{-i}=2X_0+\beta X .
\]
Hence $\limsup_{X\to\infty}N(X)/X\le 24\eta+144/(\eta^2K)$ for every $\eta\in(0,\frac1{20}]$. If
$K\ge 8000$ we take $\eta=K^{-1/3}$ and obtain the bound $168K^{-1/3}$. If $K<8000$ the bound
$168K^{-1/3}>1$ is trivial.
\end{proof}

\section{Proofs of Theorem \texorpdfstring{\ref{thm:main}}{1.1} and Corollary \texorpdfstring{\ref{cor:psr}}{1.2}}\label{sec:proofs}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $\varepsilon>0$. Choose an integer $K\ge 2$ with $168K^{-1/3}<\varepsilon/3$ and
$1/K<\varepsilon/3$, and then an integer $t\ge 1$ with $K2^{-t}<\varepsilon/3$. Consider the
following sets of integers $n\ge 2$.
\begin{itemize}[leftmargin=2.2em]
\item $E_1$: for some prime $p\le K$, no prime $\ell\equiv-1\pmod{p^t}$ satisfies $\ell\parallel n$.
By Lemma~\ref{lem:small}(ii), $E_1$ has density zero.
\item $E_2$: $p^t\mid n$ for some prime $p\le K$. Its upper density is at most
$\sum_{p\le K}p^{-t}\le K2^{-t}<\varepsilon/3$.
\item $E_3$: $r^2\mid n$ for some prime $r>K$. Its upper density is at most
$\sum_{r>K}r^{-2}\le 1/K<\varepsilon/3$.
\item $E_4$: $r^2\mid s(n)$ for some prime $r>K$. By Theorem~\ref{thm:tail} its upper density is at
most $168K^{-1/3}<\varepsilon/3$.
\end{itemize}
Let $n\ge 2$ be outside $E_1\cup E_2\cup E_3\cup E_4$. For each prime $p\le K$ we have $v_p(n)<t$,
so $v_p(s(n))=v_p(n)$ by Lemma~\ref{lem:small}(i). For each prime $r>K$ we have $v_r(n)\le 1$ and
$v_r(s(n))\le 1$. Hence $\PP(s(n))=\PP(n)$. The set of $n$ with $\PP(s(n))\ne\PP(n)$ therefore has
upper density less than $\varepsilon$, for every $\varepsilon>0$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:psr}]
Let $k\ge 2$. A positive integer $m$ is $k$-free if and only if every exponent occurring in $\PP(m)$
is smaller than $k$. So if $n\ge 2$ and $\PP(s(n))=\PP(n)$, then $n$ is $k$-free if and only if
$s(n)$ is $k$-free, and the first statement follows from Theorem~\ref{thm:main}. The second follows
because the $k$-free integers have density $1/\zeta(k)$.
\end{proof}

\section{Remarks}\label{sec:remarks}

\begin{remark}[The rate]
We have not tried to optimize Theorem~\ref{thm:tail}. Using $\sum_{r>K}r^{-2}\ll 1/(K\log K)$ in the
proof of Proposition~\ref{prop:medium} improves the bound to $O((K\log K)^{-1/3})$. One expects the
true order of magnitude to be that of $\sum_{r>K}r^{-2}$, that is, $1/(K\log K)$. In our argument
the loss comes from the conditions \ref{G2} and \ref{G3}, which exclude a proportion of order $\eta$
of all integers.
\end{remark}

\begin{remark}[The conjecture of Erd\H{o}s, Granville, Pomerance and Spiro]
Theorem~\ref{thm:tail} is an instance of the phenomenon predicted in~\cite{EGPS90}. Let $f(m)$ be any
function tending to infinity with $m$, and let $\mathcal{A}_f$ be the set of integers $m$ divisible
by $r^2$ for some prime $r>f(m)$; this set has density zero. Then $s^{-1}(\mathcal{A}_f)$ has density
zero. Indeed, for every $K$ there is $M\ge 1$ such that $f(m)>K$ for $m>M$; the integers $n$ with
$s(n)\le M$ are primes or satisfy $n\le M^2$ (a composite $n$ has $s(n)\ge\sqrt n$), so they form a
set of density zero; and for the remaining $n\in s^{-1}(\mathcal{A}_f)$ some prime $r>K$ has
$r^2\mid s(n)$, so Theorem~\ref{thm:tail} applies.
\end{remark}

\begin{remark}[General moduli]
Lemma~\ref{lem:area} involves an arbitrary modulus $D$, and Proposition~\ref{prop:count} holds, with
the same proof, when $r^2$ is replaced by any integer $D\ge 1$ coprime to $\sigma(B)$. We have used
only $D=r^2$.
\end{remark}

\begin{remark}[The size of $X$]\label{rem:size}
The argument is asymptotic in a strong sense. With $\eta=\frac1{20}$, the condition
$Z\ge L^{40}$ of~\eqref{eq:large} implies $Z>L^{16}$, and already this weaker inequality fails for
all $3\le X<10^{31000}$. No numerical experiment can test Theorem~\ref{thm:tail} at the scale at which the
proof operates. What can be tested are the individual statements. We checked
Proposition~\ref{prop:count}, Lemma~\ref{lem:slopes} and a scaled-down version of
Proposition~\ref{prop:choice} on large families of small cases and found no counterexample. As an
illustration that is not used anywhere in the proof: among the integers $2\le n\le 10^7$, the number of
those for which $r^2\mid s(n)$ for some prime $r>K$ equals $0.93$, $0.93$, $0.91$ and $0.81$ times
$10^7\sum_{r>K}r^{-2}$ for $K=10$, $30$, $100$ and $300$, respectively.
\end{remark}

\section{Formal verification}\label{sec:lean}

\begin{sloppypar}
The proof has been formalized in Lean~4~\cite{dMU21} with Mathlib~\cite{mathlib20}, relative to two
classical theorems. The source files are available at
\url{https://github.com/Pollodumas/powerfree-aliquot}. All the formal theorems are in the
namespace \lean{PowerfreeAliquot}. There, $s(n)$ is defined as the sum of the elements of
\lean{n.properDivisors}, and $\sigma$ is Mathlib's \lean{ArithmeticFunction.sigma 1}.
\end{sloppypar}

\subsection*{What is proved}
The final theorems of the development are the following three implications.
\begin{center}\small
\begin{tabular}{@{}l@{\ \ }l@{}}
\lean{mainTheorem\_of\_hypotheses}: &
  \lean{BrunTitchmarsh C} $\to$ \lean{DirichletDivergence} $\to$ \lean{MainTheorem} \\[2pt]
\lean{conjecture\_of\_hypotheses}: &
  \lean{BrunTitchmarsh C} $\to$ \lean{DirichletDivergence} $\to$ \\
 & \quad $\forall k\ge 2$, \lean{PollackSinghaRoyConjecture k} \\[2pt]
\lean{tailEstimate\_of\_brunTitchmarsh}: &
  \lean{BrunTitchmarsh C} $\to$ \lean{TailEstimate}
\end{tabular}
\end{center}
\begin{sloppypar}
Here \lean{MainTheorem}, \lean{PollackSinghaRoyConjecture k} and \lean{TailEstimate} are the formal
statements of Theorem~\ref{thm:main}, of the first assertion of Corollary~\ref{cor:psr}, and of
Theorem~\ref{thm:tail} with an unspecified constant in place of $168$. A set $E$ of positive integers
has density zero, in these statements, if for every integer $M\ge 1$ there is $N_0$ such that
$M\cdot\#(E\cap[1,N])\le N$ for all $N\ge N_0$. The formal sets are subsets of $[1,N]$; in
particular the formal set of Theorem~\ref{thm:tail} contains $n=1$, because $s(1)=0$, and this
changes no statement. The two hypotheses are propositions, not axioms:
\end{sloppypar}
\begin{itemize}[leftmargin=2.2em]
\item \lean{BrunTitchmarsh C}: for all integers $M\ge 1$, $a$ and $y$ with $\gcd(a,M)=1$ and
$M^4\le y$, we have $\pi(y;M,a)\,\varphi(M)\,\lfloor\log_2 y\rfloor\le C\,y$. By Lemma~\ref{lem:BT}
this holds with $C=4$.
\item \lean{DirichletDivergence}: for every integer $q\ge 1$ and every $B$ there is a finite set of
primes $\ell\equiv-1\pmod q$ with $\sum 1/\ell\ge B$. This is the form of Dirichlet's theorem used in
the proof of Lemma~\ref{lem:small}(ii).
\end{itemize}
Everything else is derived from the axioms of Lean and Mathlib. Table~\ref{tab:lean} lists the
correspondence with the statements of the paper. Four files do not appear in it: \lean{Statements},
which contains the formal statements; \lean{Selection}, an earlier form of Lemma~\ref{lem:select}
for lists, which the final theorems do not use; \lean{Imports}, which lists the Mathlib modules
used; and \lean{Audit}, which contains the checks described below.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
Statement in the paper & Formal theorem & File \\
\midrule
Lemma~\ref{lem:trivial} (with $\log_2$) & \lean{s\_le\_mul\_log} & \lean{Sums} \\
Lemma~\ref{lem:mertens} & not used; see \lean{chebyshevDyadic} & \lean{Chebyshev} \\
Lemma~\ref{lem:BT} & hypothesis \lean{BrunTitchmarsh} & \lean{MediumPrimes} \\
Lemma~\ref{lem:small}(i) & \lean{pow\_dvd\_s\_iff}, \lean{factorization\_s\_eq} & \lean{Reductions}, \lean{Main} \\
Lemma~\ref{lem:small}(ii) & \lean{card\_no\_exact\_prime\_le}, with the & \lean{SmallPrimes} \\
 & hypothesis \lean{DirichletDivergence} & \\
Lemma~\ref{lem:split}, congruence~\eqref{eq:det} & \lean{s\_mul\_of\_coprime}, \lean{det\_dvd\_of\_dvd} & \lean{Basic} \\
Lemma~\ref{lem:slopes} & \lean{eq\_of\_mul\_s\_eq} & \lean{Slopes} \\
Lemma~\ref{lem:area} & \lean{det\_le\_G\_sub}, \lean{card\_le\_of\_det} & \lean{Area} \\
Proposition~\ref{prop:count} & \lean{card\_mul\_sq\_le} & \lean{Counting} \\
Lemma~\ref{lem:exc} & \lean{card\_not\_g2\_le}, \lean{card\_not\_g3\_le}, & \lean{Exceptional} \\
 & \lean{card\_not\_g4\_le} & \\
Lemma~\ref{lem:select} & \lean{exists\_selection\_finset} & \lean{SelectionFinset} \\
Lemma~\ref{lem:thin} & \lean{s\_mul\_le\_two\_mul} & \lean{Reductions} \\
Proposition~\ref{prop:choice} & \lean{exists\_factorization} & \lean{Choice} \\
Proposition~\ref{prop:large} & \lean{card\_large\_primes\_le}, & \lean{LargePrimes}, \\
 & \lean{card\_good\_large\_primes\_le} & \lean{PropLarge} \\
Proposition~\ref{prop:medium} & \lean{card\_medium\_primes\_le} & \lean{MediumPrimes} \\
Proposition~\ref{prop:dyadic} & \lean{card\_tailSet\_le}, \lean{tail\_bound} & \lean{Tail}, \lean{Parameters} \\
Theorem~\ref{thm:tail} & \lean{tailEstimate\_of\_brunTitchmarsh} & \lean{Parameters} \\
Theorem~\ref{thm:main} & \lean{mainTheorem\_of\_hypotheses} & \lean{Main} \\
Corollary~\ref{cor:psr} (first assertion) & \lean{conjecture\_of\_mainTheorem}, & \lean{Corollary}, \\
 & \lean{conjecture\_of\_hypotheses} & \lean{Main} \\
\bottomrule
\end{tabular}
\caption{Correspondence between the paper and the formal development.}\label{tab:lean}
\end{table}

\subsection*{How the formal proof differs from the printed one}
The formal proof uses the same ingredients as the proof printed above: the area lemma, the two-step
selection, the conditions \ref{G1}--\ref{G4}, and the three ranges of primes. It is not a
transcription of it. It works with integers and rational numbers only, and several counting steps
are carried out differently.
\begin{itemize}[leftmargin=2.2em]
\item The integers $n\le N$ are counted directly, without dyadic blocks, and $\log_2N$ means
$\lfloor\log_2N\rfloor$. The parameters are integers: for $\eta=1/m$ with an integer $m\ge 8$, the
role of $Z=X^{\eta^2}$ is played by $2^{\zeta}$ with $\zeta=\lfloor\log_2N/m^2\rfloor$, and the
roles of $L^8$, $L^6$ and $L^{16}$ by $mb$, $2mb^2$ and $8m^4b^3$ with $b=\lfloor\log_2N\rfloor+1$.
The formal window for the product $A$ is $(r/(8m^3b^2),\,r\,mb]$. It is not symmetric about $r$,
and $8m^4b^3$ is the ratio of its endpoints.
\item Lemma~\ref{lem:mertens} is not used. For \ref{G2}, the number of $n\le N$ whose $Z$-smooth
part exceeds $Z^{\mu}$ is at most $(4N+4Z)/\mu$, because the product of these smooth parts divides
$N!$ and hence, by Legendre's formula, a power of $Z!$. For \ref{G3} and \ref{G4} the only
information on primes is Chebyshev's bound
$\#\{t<p\le 2t\}\cdot\lfloor\log_2t\rfloor\le 2t$, which is proved in the development from
$\prod_{t<p\le 2t}p\mid\binom{2t}{t}$. In \ref{G4} the sum over $R$ is bounded by counting, for each
integer, its squarefree divisors with all prime factors $\ge Z$.
\item In Proposition~\ref{prop:medium} any prime factor $P\ge Z$ of $n$ is used, not necessarily
the largest.
\item In Lemma~\ref{lem:small}(ii) the Chinese remainder theorem is replaced by Legendre's sieve,
proved by induction on the set of primes.
\item The constants are different. The formal counterpart of Proposition~\ref{prop:dyadic} is the
bound $(80/m+12\,C\,m^2/K)\,N$ for the number of $n\le N$ with $r^2\mid s(n)$ for some prime $r>K$,
valid for $N\ge N_0(m,K)$.
\end{itemize}

\subsection*{What is not formalized}
The two hypotheses: the Brun--Titchmarsh inequality and Dirichlet's theorem in the form above. At
the time of writing Mathlib contains Dirichlet's theorem on primes in arithmetic progressions, but
not in this quantitative form, and it does not contain the Brun--Titchmarsh inequality. Also not
formalized are the second assertion of Corollary~\ref{cor:psr} (the density $1/\zeta(k)$) and the
remarks of Section~\ref{sec:remarks}. Because of the differences listed above, the formal
development does not check the printed estimates that rest on Lemma~\ref{lem:mertens}, nor the
specific constants of Lemma~\ref{lem:exc}, of Propositions~\ref{prop:large}--\ref{prop:dyadic} and
of Theorem~\ref{thm:tail}; it checks that the theorems follow from the two hypotheses by an argument
with the same structure.

\subsection*{How it was checked}
\begin{sloppypar}
The development (about $4600$ lines in $22$ files, and a root file that imports them) compiles with
Lean~4.37.0 and Mathlib at the tag
\lean{v4.37.0} (commit \lean{b19a33db3379}). It contains no \lean{sorry} and declares no axioms. For
the theorems of Table~\ref{tab:lean} and the lemmas they rest on ($45$ theorems in all) the command
\lean{\#print axioms} reports no axioms other than the three standard ones, \lean{propext},
\lean{Classical.choice} and \lean{Quot.sound}. All the compiled modules were replayed with
\lean{leanchecker}. In addition, these theorems, the formal statements, the two hypotheses and all
the declarations they depend on ($12886$ declarations, most of them from Mathlib) were exported with
\lean{lean4export}~3.1.0 and checked by the independent type checker \lean{nanoda}~0.4.31, with only
the three axioms above permitted; it reported no errors.
\end{sloppypar}

A formal proof certifies that the formal statements follow from the axioms and the stated
hypotheses. It does not certify that the statements say what the paper says; the definitions in the
files \lean{Basic} and \lean{Statements}, and the two hypotheses, are short and are meant to be read.

\section*{Statement of AI usage}

This paper comes out of the author's research on aliquot sequences, which he directs and carries
out with AI assistants. The problem treated here came up in that research, and the AI system that
found the proof, \proofmodel, worked from the author's questions and from his intuitions about
aliquot sequences. The proof itself, meaning the area argument, the choice of $A$ and the estimates
that follow, was found and first written down by that system. It was then audited step by
step, tested numerically at the level of its individual lemmas, and rewritten in the present form
with Claude (Anthropic; model Claude Fable~5.2), which also wrote the Lean formalization described
in Section~\ref{sec:lean}. A further independent reading was made with \secondreader; it
led to several clarifications in Sections~\ref{sec:choice} and~\ref{sec:tail}. The search of the
literature was also AI-assisted.

At the time of writing, no human expert has refereed the argument, and the author is circulating it
for that purpose. The author takes responsibility for the content of this paper. His own
contribution is the direction of the research and the questions and intuitions from which the AI
system started.

\end{document}